\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\GT}{\mathrm{GTam}}
\newcommand{\Dx}{\mathrm{Dext}}
\newcommand{\se}{\preceq}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{Greedy Tamari posets: the anti-isomorphism with the dexter posets, and joins}
\hypersetup{pdftitle={Greedy Tamari posets: the anti-isomorphism with the dexter posets, and joins},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
We prove two conjectures about greedy versions of the Tamari lattice. The first one is due to Bousquet-M\'elou and Chapoton and says that the greedy Tamari poset and the dexter poset on Dyck paths of size $n$ are anti-isomorphic. The second one is due to Chenevi\`ere and says that all greedy alt $\nu$-Tamari posets are join-semilattices. For the second one we encode a path by a sequence of integers, describe the order in terms of these sequences, and give a formula for the join. Both theorems are formalized in Lean~4.
\end{abstract}

\section{Introduction}
A \emph{Dyck path} of size $n$ is a word with $n$ up steps $u$ and $n$ down steps $d$ such that no prefix has more down steps than up steps. The \emph{excursion} of an up step is the shortest factor that starts with this step and has as many up steps as down steps.

Let $P$ be a Dyck path with a factor $du$. Let $D$ be the largest factor of $P$ that starts with this $u$ and is itself a Dyck path. Then $D$ is the union of the consecutive excursions that follow $d$, and $P=A\,d\,D\,B$, where $B$ is empty or starts with $d$. The path $Q=A\,D\,d\,B$ is obtained from $P$ by a \emph{greedy Tamari rotation}. The \emph{greedy Tamari poset} $\GT_n$ is the set of Dyck paths of size $n$ with the reflexive and transitive closure of these rotations. It is the case $m=1$ of the greedy $m$-Tamari posets, whose intervals were counted by Bousquet-M\'elou and Chapoton~\cite{bmc}, and it is a special case of an order introduced by Dermenjian~\cite{der}.

Now let $P=A\,d^kF\,B$, where $k\ge1$, $F$ is the excursion of an up step, and $B$ is empty or starts with $u$. For $1\le j\le k$, the path $Q=A\,d^{k-j}F\,d^jB$ is obtained from $P$ by a \emph{dexter rotation}. The \emph{dexter poset} $\Dx_n$ is the set of Dyck paths of size $n$ with the reflexive and transitive closure of these rotations. Chapoton~\cite{cha} introduced it and proved that it is a meet-semilattice.

Bousquet-M\'elou and Chapoton expected that $\GT_n$ and $\Dx_n$ are anti-isomorphic, through a bijection that goes from Dyck paths to binary trees, performs a left-right symmetry there, and then comes back to Dyck paths by the same bijection \cite[Section~1]{bmc}. This is stated as Conjecture~7.2.4 in Chenevi\`ere's thesis~\cite{che}. We prove it. Every nonempty Dyck path can be written in exactly one way as $x\,u\,y\,d$ with Dyck paths $x$ and $y$. We define a map $\Phi$ on Dyck paths by
\begin{equation}\label{eq:phi}
 \Phi(\varnothing)=\varnothing,\qquad \Phi(x\,u\,y\,d)=\Phi(y)\,u\,\Phi(x)\,d .
\end{equation}
It is an involution, and it preserves the size. If $x\,u\,y\,d$ is represented by the binary tree whose left and right subtrees represent $x$ and $y$, then $\Phi$ is the left-right symmetry of binary trees.

\begin{theorem}\label{thm:anti}
Let $P$ and $Q$ be Dyck paths of size $n$. Then $P\le Q$ in $\GT_n$ if and only if $\Phi(Q)\le\Phi(P)$ in $\Dx_n$. In particular, $\GT_n$ and $\Dx_n$ are anti-isomorphic.
\end{theorem}

The second theorem is about a larger family. Let $\nu=(\nu_0,\dots,\nu_n)$ be a sequence of nonnegative integers. We also write $\nu$ for the lattice path $E^{\nu_0}NE^{\nu_1}N\cdots NE^{\nu_n}$ with north steps $N$ and east steps $E$. A \emph{$\nu$-path} is a lattice path with the same endpoints as $\nu$ that is weakly above $\nu$. Let $N_i$ be the $i$-th north step of a $\nu$-path. An \emph{increment vector} is a sequence $\delta=(\delta_1,\dots,\delta_n)$ of integers with $0\le\delta_i\le\nu_i$. The \emph{$\delta$-altitude} starts at $0$, increases by $\delta_i$ at $N_i$, and decreases by $1$ at every east step. The \emph{$\delta$-excursion} of $N_i$ is the shortest factor that starts with $N_i$ and has the same $\delta$-altitude at both ends. The alt $\nu$-Tamari lattices of Ceballos and Chenevi\`ere~\cite{cc} are defined by exchanging an east step with the $\delta$-excursion that follows it. In the greedy version, an east step $E$ that is followed by a north step is exchanged with the union $D$ of all consecutive $\delta$-excursions that follow it:
\[
 A\,E\,D\,B\ \longrightarrow\ A\,D\,E\,B .
\]
This is a \emph{greedy $\delta$-rotation}. The \emph{greedy alt $\nu$-Tamari poset} $\GT_\nu(\delta)$ is the set of $\nu$-paths with the reflexive and transitive closure of the greedy $\delta$-rotations \cite[Definition~7.2.5]{che}. Chenevi\`ere conjectured, after Proposition~7.2.7 of~\cite{che}, that all these posets are join-semilattices.

\begin{theorem}\label{thm:join}
For every path $\nu$ and every increment vector $\delta$, the poset $\GT_\nu(\delta)$ is a join-semilattice.
\end{theorem}

If $\delta=(0,\dots,0)$, this is known: Chenevi\`ere~\cite{che} derived it from a result of Nadeau and Tewari~\cite{nt}. Baril, Bousquet-M\'elou, Kirgizov, and Naima~\cite{bbkn} studied this case for Dyck paths under the name \emph{ascent lattice}. If $\nu=(0,1,\dots,1)$ and $\delta=(1,\dots,1)$, then $\GT_\nu(\delta)$ is $\GT_n$, so Theorems~\ref{thm:anti} and~\ref{thm:join} together give a new proof that the dexter posets are meet-semilattices. If $\delta_i=\nu_i$ for all $i$, then $\GT_\nu(\delta)$ is the order of Dermenjian~\cite{der}, which contains the greedy $m$-Tamari posets.

\section{The anti-isomorphism}
We call a greedy Tamari rotation $A\,d\,D\,B\to A\,D\,d\,B$ \emph{final} if $B$ is empty. We call a dexter rotation $A\,d^kF\,B\to A\,d^{k-j}F\,d^jB$ \emph{final} if $B$ is empty. A final rotation is a rotation at the end of the path.

Let $p=u\,p_1\,d\,u\,p_2\,d\cdots u\,p_m\,d$ be a nonempty Dyck path, where $p_1,\dots,p_m$ are Dyck paths, and let $x$ be a Dyck path. By~\eqref{eq:phi},
\begin{equation}\label{eq:insert}
 \Phi(x\,p)=\Phi(p_m)\,u\,\Phi(p_{m-1})\,u\cdots\Phi(p_1)\,u\,\Phi(x)\,d^m .
\end{equation}

\begin{lemma}\label{lem:cases}
Let $P=x\,u\,y\,d$ with Dyck paths $x$ and $y$.
\begin{enumerate}
\item[\textup{(a)}] The greedy Tamari rotations of $P$ that are not final are the rotations of $y$ and the rotations of $x$ that are not final. The final ones are
$\;s\,u\,q\,d\,p\to s\,u\,q\,p\,d$, where $P=s\,u\,q\,d\,p$ with Dyck paths $s$, $q$, and $p\ne\varnothing$.
\item[\textup{(b)}] The dexter rotations of $P$ that are not final are the rotations of $x$ and the rotations of $y$ that are not final. The final ones are
\[
 z_1\,u\cdots z_j\,u\,q\,d^j\,u\,y\,d\ \longrightarrow\ z_1\,u\cdots z_j\,u\,q\,u\,y\,d\,d^j,
\]
where $j\ge1$ and $x=z_1\,u\cdots z_j\,u\,q\,d^j$ with Dyck paths $z_1,\dots,z_j$, and $q$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In a rotation that is not final, $D$ is followed by $d$. If $D$ is in $x$, then the step $d$ before $D$ is also in $x$, and $D$ is not at the end of $x$, because $x$ is followed by $u$. So this is a rotation of $x$ that is not final. If $D$ is in $y$, then the step $d$ before $D$ is in $y$, since the step before $y$ is $u$. This is a rotation of $y$, and it can be final or not final, because $y$ is followed by $d$ in $P$. If $D$ contains the step $u$ between $x$ and $y$, then it contains the excursion $u\,y\,d$ of this step, and the rotation is final. Conversely, every rotation of $y$ and every rotation of $x$ that is not final is a rotation of $P$. In a final rotation, $P=A\,d\,p$ with a nonempty Dyck path $p$. Then $A\,d$ is a nonempty Dyck path, so it is $s\,u\,q\,d$.

(b) In a rotation that is not final, $F$ is followed by $u$. The step $u$ between $x$ and $y$ has the excursion $u\,y\,d$, which is at the end of $P$. So $F$ is in $x$ or in $y$. In $x$, it can be at the end of $x$, because $x$ is followed by $u$. In $y$, it cannot be at the end of $y$, because $y$ is followed by $d$. In a final rotation, $F$ is an excursion that ends at the end of $P$, so $F=u\,y\,d$, and $x$ ends with at least $j$ down steps. We cut $x$ before the up steps that are matched with the last $j$ down steps, and get the form in the statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:anti}]
We prove by induction on the size that $P\to Q$ is a greedy Tamari rotation if and only if $\Phi(Q)\to\Phi(P)$ is a dexter rotation, and that one of them is final if and only if the other one is. This gives the theorem.

Let $P=x\,u\,y\,d$, so that $\Phi(P)=\Phi(y)\,u\,\Phi(x)\,d$. By induction, the rotations $y\to y'$ and the rotations $x\to x'$ that are not final correspond to the dexter rotations $\Phi(y')\to\Phi(y)$ and to the dexter rotations $\Phi(x')\to\Phi(x)$ that are not final. By Lemma~\ref{lem:cases}, the rotations that are not final correspond to each other.

For a final greedy rotation $P=s\,u\,q\,d\,p\to Q=s\,u\,q\,p\,d$, we write $p=u\,p_1\,d\cdots u\,p_m\,d$ with $m\ge1$ and $W=\Phi(p_m)\,u\cdots\Phi(p_1)\,u$. By~\eqref{eq:insert},
\[
 \Phi(Q)=\Phi(q\,p)\,u\,\Phi(s)\,d=W\,\Phi(q)\,d^m\,u\,\Phi(s)\,d,\qquad
 \Phi(P)=W\,\Phi(s\,u\,q\,d)\,d^m=W\,\Phi(q)\,u\,\Phi(s)\,d\,d^m .
\]
So $\Phi(Q)\to\Phi(P)$ is a final dexter rotation with $j=m$. By Lemma~\ref{lem:cases}(b) and since $\Phi$ is a bijection, every final dexter rotation is obtained exactly once in this way.
\end{proof}

\section{Codes of paths}
In the rest of the note we fix $\nu$ and $\delta$. Let
\[
 T_0=\sum_{i=0}^n\nu_i-\sum_{i=1}^n\delta_i,\qquad T_i=T_{i-1}+\delta_i\quad(1\le i\le n).
\]
We consider the lattice paths from the south-west to the north-east with $n$ north steps and $T_n=\sum\nu_i$ east steps such that the $\delta$-altitude is never smaller than $-T_0$. All $\nu$-paths have this property: before $N_{i+1}$, a $\nu$-path has at most $\nu_0+\dots+\nu_i\le T_0+\delta_1+\dots+\delta_i$ east steps. We call these lattice paths \emph{admissible}. The final $\delta$-altitude is $-T_0$.

We read an admissible path $P$ with a stack of \emph{slots}, which are the numbers $1,\dots,T_n$. At the beginning, the stack contains $1,\dots,T_0$, and $T_0$ is on the top. The step $N_i$ puts the $\delta_i$ slots $T_{i-1}+1,\dots,T_i$ on the stack in increasing order. An east step removes the slot on the top. We say that it \emph{closes} this slot. The size of the stack is the $\delta$-altitude plus $T_0$, so every slot is closed exactly once. The numbers in the stack increase from the bottom to the top. Let $c_P(x)$ be the number of north steps before the east step that closes the slot $x$, and let $o(x)=\min\{i:x\le T_i\}$ be the number of north steps after which the slot $x$ exists. We call $c_P$ the \emph{code} of $P$.

\begin{lemma}\label{lem:code}
The map $P\mapsto c_P$ is a bijection from the admissible paths to the functions $c:\{1,\dots,T_n\}\to\{0,\dots,n\}$ with the following properties.
\begin{enumerate}
\item[\textup{(V1)}] $o(x)\le c(x)$ for all $x$.
\item[\textup{(V2)}] If $v<x$ and $c(v)\ge o(x)$, then $c(x)\le c(v)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(V1) is clear for $c_P$. If $v<x$ and $c_P(v)\ge o(x)$, then $v$ is closed after $x$ is put on the stack. (If $o(v)=o(x)$, both slots are put on the stack at the same time.) Since $x$ is above $v$ in the stack, $x$ is closed before $v$, and this proves (V2). The code determines the path, because the number of east steps between $N_i$ and $N_{i+1}$ is the number of slots $x$ with $c_P(x)=i$. Conversely, let $c$ satisfy (V1) and (V2). We construct a path. After $N_i$, we add east steps as long as the slot $s$ on the top satisfies $c(s)=i$. We show by induction on $i$ that all slots $x$ that are on the stack after $N_i$ satisfy $c(x)\ge i$, so that the path has the code $c$. For $i=0$ we start with the initial stack, and the statement is clear. For $i\ge1$ it is clear for the new slots by (V1). Let $x$ be an older slot that is still on the stack when $N_i$ is added. Then $c(x)\ge i-1$ by induction, and the slot $s$ on the top at that time satisfies $c(s)\ge i$. If $c(x)=i-1$, then $x<s$, and $c(x)\ge o(s)$ because $s$ is on the stack. So $c(s)\le c(x)=i-1$ by (V2), a contradiction. After $N_n$, all slots $x$ on the stack satisfy $c(x)=n$ and are closed.
\end{proof}

For an admissible path $P$ and a slot $x$, let
\[
 S_P(x)=\{n\}\cup\{c_P(v): v\le x,\ c_P(v)\ge o(x)\}.
\]
We have $c_P(x)\in S_P(x)$ by (V1), and
\begin{equation}\label{eq:min}
 c_P(x)=\min S_P(x)
\end{equation}
by (V2).

\begin{lemma}\label{lem:rot}
Let $P$ be an admissible path.
\begin{enumerate}
\item[\textup{(a)}] Let $P=A\,E\,D\,B\to P'=A\,D\,E\,B$ be a greedy $\delta$-rotation, and let $s$ be the slot closed by this step $E$ in $P$. Then $P'$ is admissible, $c_{P'}(x)=c_P(x)$ for all $x\ne s$, and $c_{P'}(s)$ is an element of $S_P(s)$ greater than $c_P(s)$.
\item[\textup{(b)}] Let $s$ be a slot with $c_P(s)<n$ such that $c_P(v)\ne c_P(s)$ for all $v<s$. Then the east step that closes $s$ is followed by a north step, and so $P$ has a greedy $\delta$-rotation that changes only the code of $s$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A union of $\delta$-excursions closes only slots that it puts on the stack. So the steps of $D$ close the same slots in $P$ and in $P'$, and after $A\,E\,D$ and after $A\,D\,E$ the stack is the same. Hence $P'$ is admissible, and only the code of $s$ changes. The new value $k$ is the number of north steps in $A\,D$. It is greater than $c_P(s)$, because $D$ contains a north step. If $B$ is empty, then $k=n$. If $B$ is not empty, then it does not start with a north step, because the $\delta$-excursion of this step would belong to $D$. (Every north step $N_i$ of an admissible path has a $\delta$-excursion, because the final $\delta$-altitude is $-T_0$, which is the smallest one.) So $B$ starts with an east step. In $P$, this step closes the slot $v$ that was just below $s$ in the stack. So $v<s$ and $c_P(v)=k>c_P(s)\ge o(s)$, and $k\in S_P(s)$.

(b) After the step that closes $s$ there is another step, because $c_P(s)<n$. If it were an east step, it would close the slot $v$ just below $s$. Then $v<s$ and $c_P(v)=c_P(s)$, a contradiction.
\end{proof}

\section{The order and the joins}
For admissible paths $P$ and $Q$, we write $P\se Q$ if $c_Q(x)\in S_P(x)$ for all slots $x$.

\begin{proposition}\label{prop:order}
The relation $\se$ is a partial order on the admissible paths. For $\nu$-paths $P$ and $Q$, we have $P\le Q$ in $\GT_\nu(\delta)$ if and only if $P\se Q$.
\end{proposition}
\begin{proof}
The relation is reflexive. If $P\se Q$, then $c_P(x)\le c_Q(x)$ for all $x$ by~\eqref{eq:min}, so the relation is antisymmetric. Let $P\se Q\se R$ and let $x$ be a slot with $c_R(x)\ne n$. Then $c_R(x)=c_Q(v)$ with $v\le x$ and $c_Q(v)\ge o(x)$. Since $c_Q(v)\in S_P(v)$ and $c_Q(v)\neq n$, we have $c_Q(v)=c_P(w)$ with $w\le v$. So $c_R(x)=c_P(w)\in S_P(x)$. This proves $P\se R$.

If $P\to P'$ is a rotation, then $P\se P'$ by Lemma~\ref{lem:rot}(a). So $P\le Q$ implies $P\se Q$.

Conversely, let $P$ be a $\nu$-path, let $Q$ be an admissible path, and let $P\se Q$ and $P\ne Q$. We show that there is a rotation $P\to P'$ with $P'\se Q$. We have $c_P(x)\le c_Q(x)$ for all $x$. Let $i$ be the smallest number such that some slot $v$ satisfies $c_P(v)=i\ne c_Q(v)$, and let $s$ be the smallest slot with this property. Then $i<c_Q(s)\le n$. Suppose that a slot $v<s$ satisfies $c_P(v)=i$. Then $c_Q(v)=i$ by the choice of $s$, and $i\ge o(s)$ by (V1). So $c_Q(s)\le c_Q(v)=i$ by (V2) for $Q$, a contradiction. Hence Lemma~\ref{lem:rot}(b) gives a rotation $P\to P'$ that changes only the code of $s$, to some $k>i$.

We show that $c_Q(x)\in S_{P'}(x)$ for every slot $x$. This is clear if $c_Q(x)=n$. Otherwise, $c_Q(x)=c_P(v)$ with $v\le x$ and $c_P(v)\ge o(x)$. If $v\ne s$, then $c_P(v)=c_{P'}(v)$, and we are done. Let $v=s$. Then $c_P(x)\le c_Q(x)=i$. If $c_P(x)\ne c_Q(x)$, then $c_P(x)\ge i$ by the choice of $i$, so $c_P(x)=i=c_Q(x)$, a contradiction. So $c_P(x)=c_Q(x)$. In particular $x\ne s$, and $c_Q(x)=c_P(x)=c_{P'}(x)\in S_{P'}(x)$.

A rotation moves an east step to the right, past north steps. So $P'$ is again a $\nu$-path. The sum of the numbers $c_P(x)$ increases at every rotation, and it is at most $nT_n$. So after finitely many rotations we reach $Q$. In particular, $Q$ is a $\nu$-path, and $P\le Q$.
\end{proof}

The last proof shows that every admissible path $Q$ with $P\se Q$ for some $\nu$-path $P$ is a $\nu$-path. Theorem~\ref{thm:join} follows from the next statement.

\begin{theorem}\label{thm:formula}
Any two $\nu$-paths $P$ and $Q$ have a join $R$ in $\GT_\nu(\delta)$, and its code is
\[
 c_R(x)=\min\bigl(S_P(x)\cap S_Q(x)\bigr).
\]
\end{theorem}
\begin{proof}
Let $c(x)=\min(S_P(x)\cap S_Q(x))$. The set $S_P(x)\cap S_Q(x)$ contains $n$, and its elements are at least $o(x)$, so (V1) holds. If $v<x$, then the elements of $S_P(v)$ that are at least $o(x)$ belong to $S_P(x)$, and the same is true for $Q$. So if $c(v)\ge o(x)$, then $c(v)\in S_P(x)\cap S_Q(x)$ and $c(x)\le c(v)$. This is (V2). By Lemma~\ref{lem:code}, there is an admissible path $R$ with the code $c$. We have $P\se R$ and $Q\se R$ by definition. So $R$ is a $\nu$-path, and $P\le R$ and $Q\le R$ by Proposition~\ref{prop:order}.

Let $U$ be a $\nu$-path with $P\le U$ and $Q\le U$, and let $x$ be a slot. We show that $l=c_U(x)$ is in $S_R(x)$. This is clear if $l=n$. Otherwise, $l=c_P(v)=c_Q(w)$ with $v,w\le x$ and $l\ge o(x)$. By symmetry, we can assume $w\le v$. Since $l\ge o(x)\ge o(v)$, we have $l\in S_P(v)\cap S_Q(v)$, and so $c_R(v)\le l$. On the other hand, $c_R(v)\in S_P(v)$, and so $c_R(v)\ge c_P(v)=l$ by~\eqref{eq:min}. Hence $c_R(v)=l$, and $l\in S_R(x)$. So $R\se U$, and $R\le U$ by Proposition~\ref{prop:order}.
\end{proof}

\section{The formal proof}\label{sec:lean}
\begin{sloppypar}
Theorems~\ref{thm:anti} and~\ref{thm:join} are formalized in Lean~4. The files are in the commit \texttt{2827b38dd0607b}\allowbreak\texttt{27ebac1e98523}\allowbreak\texttt{8c9c5618db22b} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
theorem Dexter.greedy_anti_iso_dexter (n : Nat) :
    exists f : {w : DyckWord // w.semilength = n} ~=
        {w : DyckWord // w.semilength = n},
      forall w w', GreedyLE w.1 w'.1 <-> DexterLE (f w').1 (f w).1

theorem Greedy.greedy_joinSemilattice
    (hd : forall i, 1 <= i -> i <= n -> delta i <= nu i) :
    exists L : SemilatticeSup (NuPath nu n),
      forall a b, L.le a b <-> GTam delta a b
\end{verbatim}
}
\begin{sloppypar}
\texttt{GreedyLE} and \texttt{DexterLE} are the reflexive and transitive closures of the greedy Tamari rotations and of the dexter rotations on the Dyck words of Mathlib. In the definition of the greedy rotations, the condition that $D$ is the largest Dyck path is expressed by the condition that $B$ does not start with an up step. The theorem \texttt{greedyLE\_iff\_dexterLE\_sym} says that the map $\Phi$, which is called \texttt{sym}, exchanges the two orders, and \texttt{sym\_add\_nest} is equation~\eqref{eq:phi}. \texttt{NuPath nu n} is the type of $\nu$-paths, and \texttt{GTam delta} is the order of $\GT_\nu(\delta)$. The $\delta$-excursions are defined as in the introduction. The theorem \texttt{gtam\_iff} is Proposition~\ref{prop:order} for $\nu$-paths, and the formula of Theorem~\ref{thm:formula} is the definition \texttt{join} that is used in the proof of \texttt{greedy\_joinSemilattice}. In Lean, the slots are numbered from $0$.
\end{sloppypar}

The proof of Theorem~\ref{thm:anti} is in \path{Proofs/GrDex.lean}. It uses files from the formalization of another result on the dexter posets~\cite{dex}. The proof of Theorem~\ref{thm:join} is in \path{Proofs/GrCode.lean}, \path{GrWord.lean}, \path{GrStack.lean}, and \path{GrMain.lean} in the same folder. The file \path{Proofs/Check/Greedy.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We also checked the statements by computer before we proved them: Theorem~\ref{thm:anti} for $n\le7$, and Proposition~\ref{prop:order} and Theorem~\ref{thm:formula} for all posets $\GT_\nu(\delta)$ with $n\le4$, $\nu_0=0$, $\nu_i\le2$, and at most $60$ elements. We searched for earlier proofs on 26 December 2026 (papers that cite \cite{bmc}, arXiv, GitHub, and the web) and did not find any. Biane and Fang~\cite{bf} announce a forthcoming article on the order structure of the greedy Tamari poset.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}